\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{
  pdftitle={Piercing convex sets with hyperplanes},
  pdfauthor={Ramon I. Garcia, Bernard Lidický, and Shira Zerbib},
  pdfsubject={Hyperplane piercing with bounded matching number and partial line transversals},
  pdfkeywords={convex sets, hyperplane transversals, matching number, KKM theorem}
}

\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem{anchorclaim}{Claim}

\DeclareMathOperator{\dist}{dist}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\hyp}{\tau_{\mathrm{hyp}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\bits}{b}

\title[Piercing convex sets with hyperplanes]{Piercing convex sets with hyperplanes}
\author{Ramon I. Garcia}
\author{Bernard Lidický}
\author{Shira Zerbib}
\address[Ramon I. Garcia, Bernard Lidický, and Shira Zerbib]{Department of Mathematics, Iowa State University, Ames, Iowa 50011, USA}
\email[Shira Zerbib]{zerbib@iastate.edu}
\thanks{Bernard Lidický acknowledges support from NSF grants DMS-2152490 and
DMS-2554129 and Simons Foundation award TSM-00013439.}
\thanks{Ramon I. Garcia and Shira Zerbib were supported in part by NSF CAREER award
DMS-2336239 to Shira Zerbib. Shira Zerbib also acknowledges support from
Simons Foundation award MP-TSM-00002629 and the Scott Hanna Professorship.}

\date{December 13, 2026}

\begin{document}

\begin{abstract}
We prove that every finite family of nonempty compact connected sets in $\R^d$ with the $(p+1,2)$ property can be pierced by $p/d+O(d\log d)$ hyperplanes. This answers a question of McGinnis and Zerbib for every fixed $d$. The coefficient $1/d$ is best possible.

We also show that if $\F$ is a finite family of pairwise disjoint closed disks in the plane such that every 3 disks admit a line transversal, then some line meets at least $(1/3+\varepsilon)|\F|$ disks for an absolute $\varepsilon>0$. This improves Holmsen's $|\F|/3$ bound for disjoint disks. Finally, we prove that $d$ parallel hyperplanes pierce any finite family of translates of a compact convex set in $\R^d$ in which every $d+1$ or fewer members admit a hyperplane transversal. This generalizes a theorem of Eckhoff in the plane.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Throughout the paper, all families are finite, their members are nonempty, and all hyperplanes are affine. For integers $p\ge q\ge1$, a family $\F$ has the \emph{$(p,q)$ property} if among every $p$ members of $\F$ some $q$ have a common point. A \emph{matching} in $\F$ is a subfamily of pairwise disjoint sets. The \emph{matching number} $\nu(\F)$ is the maximum size of a matching in $\F$. Thus $\F$ has the $(p+1,2)$ property if and only if $\nu(\F)\le p$.

A collection of hyperplanes \emph{pierces} $\F$ if their union meets every member of $\F$. The \emph{hyperplane piercing number} $\hyp(\F)$ is the minimum number of hyperplanes needed to pierce $\F$. A hyperplane meeting every member of $\F$ is a \emph{hyperplane transversal} to $\F$.

How many hyperplanes suffice to pierce a family of compact convex sets in $\R^d$ with the $(p+1,2)$ property? For integers $d,p\ge1$, let $T_d(p)$ be the maximum of $\hyp(\F)$ over all such families. We have $T_d(p)\le p$, with equality for $d=1$. Indeed, the projections onto a line form a family of intervals with matching number at most $p$, so the $p$ piercing points given by Gallai's theorem~\cite{Zerbib} lift to $p$ parallel hyperplanes piercing $\F$. For $d\ge2$, projection onto a plane and a theorem of Zerbib~\cite{Zerbib} give
\begin{equation}\label{eq:planar}
 T_d(p)\le T_2(p)=\floor{p/2}+1.
\end{equation}
On the other hand, $T_d(p)\ge\ceil{p/d}$, since among $p$ points in general position in $\R^d$ at most $d$ lie on any hyperplane.

McGinnis and Zerbib~\cite{MZSurvey} asked whether $T_d(p)=p/d+O_d(1)$. In this paper we answer this question affirmatively, even for compact connected sets.

\begin{theorem}\label{thm:main}
Let $d\ge2$ and $p\ge1$ be integers. If $\F$ is a finite family of nonempty compact connected sets in $\R^d$ with the $(p+1,2)$ property, then
\begin{equation}\label{eq:main}
 \hyp(\F)\le \frac pd+16(d+1)\log_2(d+1).
\end{equation}
\end{theorem}

We also determine $T_d(p)$ exactly when $p\le d$.

\begin{proposition}\label{prop:larged}
For $1\le p\le d$ we have $T_d(p)=\ceil{\log_2(p+1)}$.
\end{proposition}

A family $\F$ of sets in $\R^d$ has the \emph{$T(k)$ property} if every subfamily of at most $k$ members admits a hyperplane transversal. In the plane, Katchalski and Liu~\cite{KatchalskiLiu} showed that for every $\delta>0$ there is a $k$ such that every family $\F$ of compact convex sets with the $T(k)$ property admits a line meeting at least $(1-\delta)|\F|$ of its members. For $k=3$, Holmsen~\cite{Holmsen} proved that some line meets at least $|\F|/3$ members and that no proportion greater than $1/2$ can be guaranteed.

Kramer showed that 5 lines suffice to pierce any family of compact convex sets in the plane with the $T(3)$ property. Eckhoff~\cite{Eckhoff1993} reduced this number to 4. McGinnis and Zerbib~\cite{MZLines} proved that 3 lines suffice even for compact connected sets. Csizmadia~\cite{Csizmadia} showed that these 3 lines can be chosen concurrent.

We improve Holmsen's bound of $1/3$ for pairwise disjoint disks.

\begin{theorem}\label{thm:disk-depth}
Let $\F$ be a family of pairwise disjoint closed disks in the plane with the $T(3)$ property. Then some line meets at least $(1/3+10^{-19})|\F|$ disks.
\end{theorem}

We also give a quantitative version of Holmsen's construction showing that no proportion greater than $1/2$ is possible even for disjoint disks.

\begin{proposition}\label{prop:half-example}
For every $n\ge3$, there is a family of $n$ pairwise disjoint closed disks in the plane with the $T(3)$ property such that every line meets at most $\ceil{n/2}+1$ disks.
\end{proposition}

Let $K$ be a compact convex set in $\R^2$ and let $\F$ be a family of translates of $K$ with the $T(3)$ property. Eckhoff~\cite{Eckhoff1973} proved that 2 parallel lines suffice to pierce $\F$. If the translates are pairwise disjoint, Katchalski and Lewis~\cite{KatchalskiLewis} showed that some line misses at most $c$ members of $\F$, for an absolute constant $c$. For disjoint congruent disks, Heppes~\cite{HeppesCongruent} showed that one can take $c=2$.

For disks, we can relax the congruence assumption in Eckhoff's theorem.

\begin{proposition}\label{thm:close-radii}
Let $\F$ be a family of closed disks in the plane with radii in $[1,400/329]$. If $\F$ has the $T(3)$ property, then 2 parallel lines pierce $\F$.
\end{proposition}

For disjoint disks, any fixed upper bound on the ratio of the largest radius to the smallest suffices if the family is large enough.

\begin{theorem}\label{thm:bounded}
Let $C\ge1$ and let $\F$ be a family of at least $\ceil{(1000C^3+1)^2}$ pairwise disjoint closed disks in the plane with radii in $[1,C]$. If $\F$ has the $T(3)$ property, then 2 parallel lines pierce $\F$.
\end{theorem}

Finally, we extend Eckhoff's theorem on translates to every dimension.

\begin{theorem}\label{thm:parallel-translates}
Let $d\ge1$ and let $S$ be a compact convex set in $\R^d$. If a family $\F$ of translates of $S$ has the $T(d+1)$ property, then $d$ parallel hyperplanes pierce $\F$.
\end{theorem}

\section{Simultaneous bisections and proof of Proposition~\ref{prop:larged}}\label{sec:splitting}

Let $\A$ be a family of compact connected sets in $\R^d$. For a continuous real-valued function $f$ on $\bigcup\A$, let $\A^+(f)$ and $\A^-(f)$ consist of the members on which $f$ is strictly positive and strictly negative, respectively. Every member missed by the zero set of $f$ belongs to one of these families. Moreover,
\begin{equation}\label{eq:sides}
 \nu(\A^+(f))+\nu(\A^-(f))\le\nu(\A),
\end{equation}
since members on opposite sides are disjoint. More generally, the matching number of the family missed by a hyperplane arrangement equals the sum of the matching numbers in its open cells. Here and below $\nu(\varnothing)=0$ and $[k]=\{1,\ldots,k\}$.

For $1\le j\le\nu(\A)$, let
\begin{equation}\label{eq:level}
 u_j(\A,f)=
 \max_{\substack{\mathcal M\subseteq\A\text{ a matching}\\ |\mathcal M|=j}}
 \ \min_{x\in\bigcup\mathcal M} f(x).
\end{equation}
Thus $u_j(\A,f)$ is the largest level $t$ for which $\{f\ge t\}$ contains a matching of size $j$. Both extrema are attained. Changing $f$ by at most $\delta$ in the uniform norm changes $u_j$ by at most $\delta$, and adding a constant to $f$ adds the same constant to $u_j$.

If $u_j(\A,f)=0$, then
\begin{equation}\label{eq:quantile}
 \nu(\A^+(f))\le j-1,\qquad
 \nu(\A^-(f))\le\nu(\A)-j.
\end{equation}
Indeed, a matching of size $j$ in $\A^+(f)$ would give a positive minimum in~\eqref{eq:level}. A matching attaining the maximum lies in $\{f\ge0\}$ and can be combined with any matching in $\A^-(f)$.

\begin{lemma}\label{lem:split}
Let $\A_1,\ldots,\A_k$ be families of compact connected sets in $\R^d$, where $1\le k\le d$. There is a hyperplane $H$ such that for every $i\in[k]$ and each open halfspace bounded by $H$, the members of $\A_i$ contained in that halfspace have matching number at most $\floor{\nu(\A_i)/2}$.
\end{lemma}

\begin{proof}
If all the families are empty, any hyperplane works. Otherwise, omit the empty families and relabel the remaining families as $\A_1,\ldots,\A_k$. For $v\in S^{d-1}$ let $g_v(x)=\ip{v}{x}$ and let $j_i=\floor{\nu(\A_i)/2}+1$. Consider the intervals
\[
 I_i(v)=[u_{j_i}(\A_i,g_v),-u_{j_i}(\A_i,-g_v)].
\]
If the left endpoint exceeded the right one, the 2 maximizing matchings would lie on opposite sides of a level strictly between the endpoints. Their union would be a matching of size $2j_i>\nu(\A_i)$. Thus each interval is nonempty. For any $t\in I_i(v)$ neither open side of $g_v=t$ contains a matching of size $j_i$ in $\A_i$.

The midpoint $m_i(v)$ of $I_i(v)$ depends continuously on $v$ by~\eqref{eq:level}, and $I_i(-v)=-I_i(v)$ gives $m_i(-v)=-m_i(v)$. By the Borsuk--Ulam theorem~\cite{Borsuk}, the continuous odd map
\[
 v\longmapsto (m_2(v)-m_1(v),\ldots,m_k(v)-m_1(v))
 \quad\text{from } S^{d-1}\text{ to }\R^{k-1}
\]
has a zero, since $k-1\le d-1$. At such a $v$ the hyperplane $g_v=m_1(v)$ has the required property.
\end{proof}

When every $\A_i$ is pairwise intersecting, Lemma~\ref{lem:split} gives a common hyperplane transversal to their union. For convex sets this is Dol'nikov's theorem~\cite{Dolnikov}. Conversely, one can obtain the lemma from Dol'nikov's theorem by replacing each nonempty $\A_i$ by the family of sets $\conv(\bigcup\mathcal M)$ over all matchings $\mathcal M$ of size $j_i$ in $\A_i$. Within each resulting family, any 2 such hulls intersect, since otherwise the corresponding matchings could be combined. A hyperplane meeting every hull leaves no such matching on either open side.

\begin{proof}[Proof of Proposition~\ref{prop:larged}]
Let $\F$ be a family of compact convex sets in $\R^d$ with $\nu(\F)\le p$ and let $h=\ceil{\log_2(p+1)}$. Then $\nu(\F)\le2^h-1$. After $i$ successive bisections the remaining members form at most $2^i$ families, each of matching number at most $2^{h-i}-1$. For $0\le i<h$ we have $2^i\le 2^{h-1}\le p\le d$, so Lemma~\ref{lem:split} bisects all these families with a single hyperplane. After $h$ steps no member remains.

For the lower bound let $t=h-1$, choose an integer $r>dt$, and take $(p+1)r-1$ points in general position in $\R^d$. Let $\F$ consist of the convex hulls of all $r$-element subsets of these points. Disjoint hulls have disjoint defining subsets, so $\nu(\F)\le p$. Any $t$ hyperplanes contain at most $dt$ of the points. Thus at least
\[
 (p+1)r-1-dt\ge pr>2^t(r-1)
\]
points lie in at most $2^t$ open cells. Some cell contains $r$ of the points and hence their convex hull. This member of $\F$ misses all $t$ hyperplanes.
\end{proof}

The same proof gives equality whenever $2^{\floor{\log_2 p}}\le d$. Indeed, the upper bound only uses $2^{h-1}\le d$, and the lower bound holds in every dimension.

We next describe how to continue the bisections when the number of families exceeds $d$. A \emph{capacity} of $\A$ is a nonnegative integer $M$ with $\nu(\A)\le M$. A family of capacity $0$ is empty. For $h\ge1$, bisecting a family of capacity $2^h-1$ leaves 2 families of capacity $2^{h-1}-1$. Thus the successive bisections form a perfect binary tree of height $h$, with $2^h-1$ vertices. We count height in vertices, starting at the leaves. A leaf has height $1$, so its bisection pierces its entire family.

In a forest of such trees, the roots are initially available. In each round we process at most $d$ available vertices. Their children become available in the next round, and unprocessed vertices remain available. Figure~\ref{fig:trees} shows how 4 rounds suffice for capacities $7$ and $3$ in $\R^3$. The first round leaves capacities $3,3,1,1$. The second bisects both families of capacity $3$ and pierces a family of capacity $1$, leaving 5 leaves for the last 2 rounds.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  vertex/.style={circle,draw,minimum size=7mm,inner sep=0pt},
  round label/.style={anchor=west,font=\scriptsize,inner sep=1.5pt}]
  \foreach \id/\x/\y/\bound/\roundnum in {
    a/-2/0/7/1, b/-3.5/-1.25/3/2, c/-.5/-1.25/3/2,
    d/-4.25/-2.5/1/3, e/-2.75/-2.5/1/3,
    f/-1.25/-2.5/1/3, g/.25/-2.5/1/4,
    h/3/0/3/1, i/2.15/-1.25/1/2, j/3.85/-1.25/1/4}{
    \node[vertex] (\id) at (\x,\y) {$\bound$};
    \node[round label] at (\id.east) {\roundnum};
  }
  \foreach \parentnode/\childnode in {a/b,a/c,b/d,b/e,c/f,c/g,h/i,h/j}{
    \draw (\parentnode)--(\childnode);
  }
\end{tikzpicture}
\caption{A schedule of $4$ rounds in $\R^3$. The number inside each circle
is the capacity of the corresponding family. The number to its right is the round in
which the vertex is processed.}\label{fig:trees}
\end{figure}

\begin{lemma}\label{lem:schedule}
A forest of perfect binary trees with $W$ vertices can be processed in at most $W/d+\ceil{\log_2 d}$ rounds.
\end{lemma}

\begin{proof}
The cases $W=0$ and $d=1$ are immediate. In each round take as many available vertices as possible, up to $d$, giving priority to those of greatest height. Let $s=\ceil{\log_2 d}$.

Until a round starts with at least $d$ vertices of greatest height, their number at least doubles from one round to the next, unless the process ends. Indeed, all vertices of greatest height are processed and, if they are not leaves, their children have greatest height in the next round. Thus this initial part lasts at most $s$ rounds, and its $j$th round, starting with $j=0$, processes at least $2^j$ vertices.

Once a round processes $d$ vertices of greatest height $h>1$, it produces $2d$ children of height $h-1$. Consider the last such full round at height $h$. If $a$ vertices of height $h$ remain, where $0<a<d$, the next round processes them and $d-a$ vertices of height $h-1$. At least
\[
 2d-(d-a)+2a=d+3a
\]
vertices of height $h-1$ are then available. If $a=0$, all $2d$ children are available. Repeating at each height shows that every subsequent round is full except possibly the last.

If the process ends in the initial part we are done. Otherwise, let $u\le s$ be the number of initial rounds and let $T$ be the total number of rounds. Counting unused places gives
\[
 dT-W\le ud-(2^u-1)+(d-1)=d(u+1)-2^u.
\]
For $0\le u<s$ the right side increases by $d-2^u\ge0$ when $u$ is increased by $1$. Its value at $s$ is at most $ds$, which proves the lemma.
\end{proof}

\begin{lemma}\label{lem:forestgeometry}
Let $\A_1,\ldots,\A_k$ be families of compact connected sets in $\R^d$. For each $i$, suppose $\A_i$ has capacity $2^{h_i}-1$ for a nonnegative integer $h_i$. Their union can be pierced by at most
\begin{equation}\label{eq:schedule}
 \frac Wd+\ceil{\log_2 d}
 \qquad\text{hyperplanes, where } W=\sum_{i=1}^k(2^{h_i}-1).
\end{equation}
\end{lemma}

\begin{proof}
Omit families of capacity $0$. In each round of Lemma~\ref{lem:schedule} use Lemma~\ref{lem:split} on the families at the selected vertices. At each selected nonleaf, assign the members missed by this hyperplane to its 2 children according to the side on which they lie. At a leaf the hyperplane meets every member. Thus every set is pierced by the time its tree is processed.
\end{proof}

\begin{corollary}\label{cor:power-of-two-minus-one}
If $p=2^h-1$ for an integer $h\ge1$, then $T_d(p)\le p/d+\ceil{\log_2d}$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:forestgeometry} to a single family of capacity $p$.
\end{proof}

\section{A bound in terms of the binary expansion of \texorpdfstring{$p+1$}{p+1}}\label{sec:partition}

For a positive integer $N$, let $\bits(N)$ denote the number of nonzero digits in its binary expansion. The following bound from the first version of this paper~\cite{GLZfirst} is useful when $\bits(p+1)$ is small. We also use it in the proof of Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:binary}
Under the hypotheses of Theorem~\ref{thm:main},
\begin{align}
 \hyp(\F)
 &\le \frac{p+1}{d}+\frac{d-2}{d}\ceil{\frac{\bits(p+1)}2}+\ceil{\log_2d}
 \label{eq:binarymain}\\
 &\le \frac pd+\left(\frac12-\frac1d\right)\floor{\log_2(p+1)}
           +\ceil{\log_2d}+1-\frac1d.\label{eq:logmain}
\end{align}
\end{theorem}

We first use $k$ hyperplanes to partition the members they miss into $2k$ families with prescribed capacities. We adapt the construction used by Zerbib~\cite{Zerbib} for~\eqref{eq:planar} and by McGinnis and Zerbib~\cite{MZSurvey} for mass partitions. We allow a different matching threshold in each region.

\begin{lemma}\label{lem:partition}
Let $d\ge2$, let $\F$ be a family of compact connected sets in $\R^d$, and let $k\ge1$ and $r_1,\ldots,r_{2k}$ be positive integers with $\sum_i r_i>\nu(\F)$. There are at most $k$ hyperplanes such that the members missed by their union can be partitioned into $2k$ possibly empty subfamilies $\F_1,\ldots,\F_{2k}$ with $\nu(\F_i)\le r_i-1$ for every $i$.
\end{lemma}

\begin{proof}
Let $N=2k$ and let $\Pi:\R^d\to\R^2$ be a surjective linear map scaled so that $\Pi(K)$ lies in the open unit disk $D$ for every $K\in\F$. We will choose $k$ lines in the plane and take their inverse images. All matchings will be chosen in the original family, since projections may introduce intersections.

Let $x\in\Delta_{N-1}=\{x\in\R^N:x_i\ge0,\ \sum_i x_i=1\}$. Divide the unit circle into $N$ consecutive counterclockwise arcs of normalized lengths $x_1,\ldots,x_N$. More precisely, let $e(t)=(\cos(2\pi t),\sin(2\pi t))$, let $t_0=0$ and $t_j=\sum_{i=1}^j x_i$ for $1\le j\le N$, and extend by $t_{j+N}=t_j+1$. Write $P_j=e(t_j)$.

For $0\le j\le N$, let $\ell_j$ be the line through $P_j$ and $P_{j+k}$, taking the tangent to the circle if the endpoints coincide. To specify the sides continuously, let
\[
 u_j=e\bigl((t_j+t_{j+k})/2\bigr),\qquad c_j=\cos\bigl(\pi(t_{j+k}-t_j)\bigr).
\]
Then $\ell_j$ has equation $\ip{u_j}{y}=c_j$. Let $H_j^+$ and $H_j^-$ be the parts of $D$ where $\ip{u_j}{y}>c_j$ and $\ip{u_j}{y}<c_j$, respectively. The region $H_j^+$ faces the arc from $t_j$ to $t_{j+k}$. It is empty for arc length $0$ and equals $D$ for arc length $1$. Since $u_{j+k}=-u_j$ and $c_{j+k}=-c_j$, the lines $\ell_j$ and $\ell_{j+k}$ coincide with opposite orientations. Thus there are at most $k$ distinct lines.

For a point of $H_0^+$ off the lines, choose the least $i\in[k]$ for which the point belongs to $H_i^-$. Such an $i$ exists since $H_k^-=H_0^+$. For a point of $H_k^+$ off the lines, use the same rule with $k+1\le i\le N$. This gives the open regions
\begin{equation}\label{eq:regions}
 R_i(x)=\begin{cases}
 \displaystyle\bigcap_{j=0}^{i-1}H_j^+\cap H_i^- & (1\le i\le k),\\[4pt]
 \displaystyle\bigcap_{j=k}^{i-1}H_j^+\cap H_i^- & (k<i\le N).
 \end{cases}
\end{equation}
The $R_i(x)$ are pairwise disjoint, and every point of $D$ off the lines belongs to one of them. A region may also contain points on a line tested later, as in Figure~\ref{fig:chords}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=2.45]
  \begin{scope}
    \clip (0,0) circle (1);
    % Colors indicate the convex regions in the McGinnis--Zerbib construction.
    \fill[orange!26] (0.3815,-2.0000)--(2.0000,-2.0000)--(2.0000,-0.3249)--(0.3527,0.2103)--(0.0134,-0.0704)--cycle;
    \fill[yellow!28] (-2.0000,-2.0000)--(0.3815,-2.0000)--(0.0134,-0.0704)--(-2.0000,-1.7360)--cycle;
    \fill[violet!19] (0.3527,0.2103)--(-0.0661,0.3464)--(0.0134,-0.0704)--cycle;
    \fill[violet!19] (-0.0661,0.3464)--(-2.0000,0.9748)--(-2.0000,-1.7360)--(0.0134,-0.0704)--cycle;
    \fill[red!21] (2.0000,-0.3249)--(2.0000,1.5731)--(0.3527,0.2103)--cycle;
    \fill[blue!21] (2.0000,1.5731)--(2.0000,2.0000)--(-0.3815,2.0000)--(-0.0661,0.3464)--(0.3527,0.2103)--cycle;
    \fill[green!22] (-0.3815,2.0000)--(-2.0000,2.0000)--(-2.0000,0.9748)--(-0.0661,0.3464)--cycle;
  \end{scope}
  \draw[black!70] (0,0) circle (1);
  \coordinate (P0) at (0:1);
  \coordinate (P1) at (36:1);
  \coordinate (P2) at (100.8:1);
  \coordinate (P3) at (144:1);
  \coordinate (P4) at (223.2:1);
  \coordinate (P5) at (280.8:1);
  \draw[black!85,thick] (P0)--(P3) (P1)--(P4) (P2)--(P5);
  \foreach \j/\a in {0/0,1/36,2/100.8,3/144,4/223.2,5/280.8}{
    \fill (P\j) circle (.014);
    \node[font=\scriptsize] at (\a:1.17) {$P_{\j}$};
  }
  \node[font=\scriptsize] at (.82,.30) {$R_1$};
  \node[font=\scriptsize] at (.36,.76) {$R_2$};
  \node[font=\scriptsize] at (-.42,.74) {$R_3$};
  \node[font=\scriptsize] at (-.80,.20) {$R_4$};
  \node[font=\scriptsize] at (-.10,-.75) {$R_5$};
  \node[font=\scriptsize] at (.63,-.47) {$R_6$};
  \node[font=\tiny, inner sep=0pt] at (.10,.16) {$R_4$};
\end{tikzpicture}
\caption{The $6$ regions for $x=(0.10,0.18,0.12,0.22,0.16,0.22)$. The central triangle and the cell to its left both lie in $R_4$.}\label{fig:chords}
\end{figure}

If $x_i=0$, the arcs defining $H_{i-1}^+$ and $H_i^+$ start at the same point and the first arc is contained in the second. Each positive side is the interior of the convex hull of its closed arc, including the cases of lengths $0$ and $1$. Thus $H_{i-1}^+\subseteq H_i^+$, and~\eqref{eq:regions} gives $R_i(x)=\varnothing$.

Let $A_i$ consist of the $x$ for which $\Pi^{-1}(R_i(x))$ contains a matching of size $r_i$ in $\F$. Then $A_i$ is relatively open in $\Delta_{N-1}$. Indeed, the projections of the members of a witnessing matching form a compact union on which the defining strict inequalities hold with a positive margin. Their coefficients vary continuously with $x$.

If the $A_i$ cover $\Delta_{N-1}$, every face spanned by vertices with indices in $I$ is covered by $\bigcup_{i\in I}A_i$, since $x_i=0$ implies $x\notin A_i$. The open KKM theorem~\cite{KKM,Zerbib} gives a point in $\bigcap_i A_i$. At this point the $N$ matchings together form a matching of size $\sum_i r_i>\nu(\F)$, a contradiction.

Choose $x$ outside $\bigcup_i A_i$. Every member missed by the lifted hyperplanes projects to a connected set avoiding all the lines and hence contained in a single region. Grouping the missed members by these regions gives the desired partition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:binary}]
Let $k=\ceil{\bits(p+1)/2}$. Write $p+1$ as a sum of $2k$ powers of $2$, allowing repetitions. If $\bits(p+1)$ is even, use the binary expansion. Otherwise split a summand $2^a$ with $a\ge1$ into 2 copies of $2^{a-1}$. Such a summand exists since $p+1\ge2$.

Apply Lemma~\ref{lem:partition} with these powers as the $r_i$. The remaining families have capacities $r_i-1$ with sum $W=p+1-2k$. By Lemma~\ref{lem:forestgeometry}, the total number of hyperplanes is at most
\begin{equation}\label{eq:accounting}
 k+\frac{p+1-2k}{d}+\ceil{\log_2d}
 =\frac{p+1}{d}+\frac{d-2}{d}k+\ceil{\log_2d}.
\end{equation}
This proves~\eqref{eq:binarymain}. Since the binary expansion has $\floor{\log_2(p+1)}+1$ positions, $2k\le\floor{\log_2(p+1)}+2$. Substituting in~\eqref{eq:accounting} gives~\eqref{eq:logmain}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:mainproof}

Let $\A$ have capacity $M>0$ and let $a,b$ be nonnegative integers with $a+b=M-1$. By a \emph{prescribed cut} of $\A$ we mean an oriented hyperplane that leaves families of capacities $a$ and $b$ on its positive and negative open sides, respectively. Recall that capacities are upper bounds, so even an empty family may have positive capacity. For a single family such a cut exists with any prescribed unit normal $v$. Indeed, if $\A$ is nonempty, take $j=\min\{a+1,\nu(\A)\}$ and cut at level $u_j(\A,g_v)$. Applying~\eqref{eq:quantile} to $g_v-u_j(\A,g_v)$ gives the required bounds.

Suppose that $M+1=\sum_{i=1}^q 2^{h_i}$ for nonnegative integers $h_i$. We can use $q-1$ prescribed cuts to obtain capacities $2^{h_i}-1$. If $q>1$, at the first cut prescribe $2^{h_1}-1$ and $M-2^{h_1}$, then repeat on the second part. For example, $12+1=8+4+1$, so we first split $12$ into $7$ and $4$, and then split $4$ into $3$ and $0$. In general the binary expansion requires at most $\floor{\log_2(M+1)}$ cuts. If each such cut is made simultaneously on $d$ families, the total capacity drops by $d$ per hyperplane. We can then apply Lemma~\ref{lem:forestgeometry} to the resulting families. The difficulty is to arrange for $d$ prescribed cuts to be made by a single hyperplane.

Unless we can reduce the matching number enough to apply induction directly, we find $d$ subfamilies with large matching numbers, which we call \emph{reserves}. In suitable coordinates they lie in narrow cones about different coordinate directions. Each time we make a prescribed cut on a family outside the reserves, we use the same hyperplane to reduce the capacity of each of $d-1$ reserves by $1$.

\subsection{Prescribing several cuts}

The next lemma uses Brouwer's fixed point theorem~\cite{Brouwer}. The role of the separation condition is to let each coefficient vary enough to achieve the corresponding cut, whatever the values of the other coefficients. For related results on prescribed fractions of measures on well-separated sets, see B\'ar\'any, Hubard and Jer\'onimo~\cite{BHJ}.

\begin{lemma}\label{lem:prescribed}
Let $h_0,q_1,\ldots,q_k$ be linearly independent affine forms on $\R^d$. For each $i\in[k]$, let $\A_i$ be a family of compact connected sets in $\R^d$ with capacity $a_i+b_i+1$, where $a_i,b_i$ are nonnegative integers. Suppose that $L_1,\ldots,L_k>0$ and that on $\bigcup\A_i$ we have
\begin{equation}\label{eq:box}
 q_i>0,\qquad |h_0|+\sum_{\ell\ne i} L_\ell |q_\ell|\le L_i q_i.
\end{equation}
There are coefficients $c_i$ with $|c_i|\le L_i$ such that $h=h_0+\sum_i c_iq_i$ satisfies
\[
 \nu(\A_i^+(h))\le a_i,\qquad \nu(\A_i^-(h))\le b_i
 \quad\text{for every }i.
\]
If some $\A_i$ is nonempty, then $h=0$ is a hyperplane.
\end{lemma}

\begin{proof}
For $c\in\prod_i[-L_i,L_i]$ and $\A_i\ne\varnothing$, let $j_i=\min\{a_i+1,\nu(\A_i)\}$ and define
\[
 \Phi_i(c)=-u_{j_i}\left(\A_i,
       \frac{h_0+\sum_{\ell\ne i}c_\ell q_\ell}{q_i}\right).
\]
For an empty family let $\Phi_i(c)=0$. Each denominator has a positive minimum on the corresponding compact union. Thus the functions inside $u_{j_i}$ depend continuously on $c$ in the uniform norm. By~\eqref{eq:box} they take values in $[-L_i,L_i]$, so $\Phi$ is a continuous self-map of the box.

By Brouwer's theorem, $\Phi$ has a fixed point $c$. At this point, adding $c_i$ to the quotient gives $u_{j_i}(\A_i,h/q_i)=0$ for every nonempty $\A_i$. On $\bigcup\A_i$, the functions $h/q_i$ and $h$ have the same sign. Hence~\eqref{eq:quantile} gives the desired bounds, since $j_i-1\le a_i$ and $\nu(\A_i)-j_i\le b_i$. By linear independence $h\not\equiv0$. If some $\A_i$ is nonempty, the level $0$ is attained in~\eqref{eq:level} for $h/q_i$, so $h$ has a zero and is therefore nonconstant.
\end{proof}

For the rest of this section write $n=d+1$ and $\widehat x=(x,1)^{\mathsf T}$. By \emph{homogeneous coordinates} we mean $y=y(x)=U\widehat x$ for an invertible real $n\times n$ matrix $U$. In particular, the $y_i$ form a basis of the space of affine forms. We use the same notation $y_i$ for the $i$th coordinate and the corresponding affine form. Whenever we use the signs of a list of affine forms, we cut only at the zeros of nonconstant forms.

\subsection{Finding the reserves}

Let $m=\nu(\F)>0$ and write
\[
 \alpha=n^{-4},\qquad \eta=n^{-6},\qquad \rho=n^{-12n}.
\]
We will use the next lemma when $m/2\ge dn^{11}$. In case \textup{(i)} this allows induction on the matching number. In case \textup{(ii)} the arrangements considered in the proof serve only to locate the reserves. None of their hyperplanes need be included in the piercing.

\begin{lemma}\label{lem:radial}
At least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item There is a collection of at most $n^{11}$ hyperplanes for which the family of all missed members of $\F$ has matching number at most $m/2$.
\item There are homogeneous coordinates $y$ and $d$ pairwise disjoint open convex regions $R_1,\ldots,R_d$ defined by the signs of at most $2n+1$ affine forms in all such that
\begin{equation}\label{eq:narrow}
 y_i>0,\qquad |y_j|<\alpha y_i\quad(j\ne i)\qquad\text{on } R_i.
\end{equation}
For each $i$, the members of $\F$ contained in $R_i$ have matching number at least $\rho m$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that \textup{(i)} fails. For each positive semidefinite matrix $T$ of trace $1$, we first find a large matching whose image under $x\mapsto T\widehat x$ lies in a narrow cone. We then choose $T$ for which the axes of $n$ such cones form a basis. A bound on the inverse of the resulting matrix will let us use these axes as coordinate directions.

\smallskip\noindent
\emph{A large matching in a narrow cone.}
Let $\mathcal P$ be the compact convex set of real symmetric positive semidefinite $n\times n$ matrices of trace $1$. Fix $T\in\mathcal P$ and write $z=T\widehat x$. We claim that there is a matching of size at least $\rho m$ on whose union $z\ne0$ and the vectors $z/\|z\|$ have diameter at most $\eta/2$.

Let $M=n^8$. Consider the arrangement given by the forms
\begin{equation}\label{eq:tests}
 z_j\quad (j\in[n]),\qquad
 z_j-\frac{a}{M}z_i\quad(i\ne j,\ -M\le a\le M,\ a\in\mathbb Z).
\end{equation}
There are at most $n+n(n-1)(2M+1)\le n^{11}$ hyperplanes. An arrangement of $N$ hyperplanes in $\R^d$ has at most $\sum_{i=0}^d\binom Ni\le(1+N)^d$ open cells. Indeed, each new hyperplane creates at most the number of cells cut out on it by the preceding ones, giving the bound by induction on $N$ and $d$. Thus our arrangement has at most $n^{12d}$ cells. Since (i) fails, the sum of their matching numbers exceeds $m/2$. Some cell contains a matching of size at least $m/(2n^{12d})\ge\rho m$.

At least one coordinate of $z$ is a nonzero affine form, since $T$ has trace $1$. Such a coordinate is either a nonzero constant or has its zero set in the arrangement. Thus $z$ does not vanish in the cell. The signs in~\eqref{eq:tests}, including the comparisons $z_j\pm z_i$, allow us to fix the same index $i$ with $|z_i|=\|z\|_\infty$ throughout the cell, breaking ties by index. Every ratio $z_j/z_i$ lies in $[-1,1]$. Since the signs of $z_i$ and $z_j-(a/M)z_i$ are fixed, the ratio cannot cross any grid point $a/M$. Thus it varies by at most $1/M$, even if some comparison vanishes identically. Since $z_i$ has fixed sign, the vectors $z/|z_i|$ have diameter at most $\sqrt n/M$ and norm at least $1$. Normalizing vectors of norm at least $1$ increases distances by at most a factor of $2$, by the triangle inequality. This proves the claim, since $2\sqrt n/M\le\eta/2$.

\smallskip\noindent
\emph{Balancing the directions.}
Choose a finite $\eta/4$-net $V$ of the unit sphere in $\R^n$. For $v\in V$ and $T\in\mathcal P$ let
\begin{align*}
 f_v(T,x)&=v\cdot T\widehat x-(1-\eta^2/2)\|T\widehat x\|,\\
 w_v(T)&=\max\left\{0,\
    \max_{\substack{\mathcal M\text{ a matching in }\F\\|\mathcal M|\ge\rho m}}
       \min_{x\in\bigcup\mathcal M} f_v(T,x)\right\}.
\end{align*}
The weights are continuous by compactness and finiteness. We have $f_v(T,x)>0$ precisely when $T\widehat x\ne0$ and its unit direction is at distance less than $\eta$ from $v$. Thus $w_v(T)>0$ gives a matching of size at least $\rho m$ in this cone. For each $T$, take the matching given by the claim and choose $v\in V$ within $\eta/4$ of one of its directions. Every direction on the union is within $3\eta/4$ of $v$, so $w_v(T)>0$.

Consider the continuous map $A:\mathcal P\to\mathcal P$ given by
\[
 A(T)=\frac{\sum_{v\in V}w_v(T)vv^{\mathsf T}}{\sum_{v\in V}w_v(T)}.
\]
If $T$ is singular and $u$ is a unit vector in its kernel, every $v$ of positive weight is within $\eta$ of a unit vector in the range of $T$, which is orthogonal to $u$. Hence
\begin{equation}\label{eq:ker}
 u^{\mathsf T}A(T)u\le\eta^2<1/n.
\end{equation}
We show that $A(T)=I/n$ for some $T$. Otherwise the largest eigenvalue $\lambda(T)$ of $A(T)$ is strictly greater than $1/n$ for every $T$, since the trace is $1$. The map
\[
 T\longmapsto\frac{\lambda(T)I-A(T)}{n\lambda(T)-1}
\]
is a continuous self-map of $\mathcal P$. Indeed, the largest eigenvalue is continuous, the numerator is positive semidefinite and singular, and the denominator is its trace. By Brouwer's theorem this map has a fixed point $T$, which must be singular. Any unit vector $u$ in its kernel then satisfies $A(T)u=\lambda(T)u$, contradicting~\eqref{eq:ker}. Thus $A(T)=I/n$ for some $T$, and~\eqref{eq:ker} shows that this $T$ is invertible.

\smallskip\noindent
\emph{Choosing a basis.}
Fix such a $T$. The directions of positive weight span $\R^n$, since $A(T)$ has full rank. Choose $n$ of them as columns of a matrix $B$ maximizing $|\det B|$. Replacing any column of $B$ by a direction $v$ of positive weight cannot increase the absolute determinant. By Cramer's rule, $|r\cdot v|\le1$ for every row $r$ of $B^{-1}$ and every such $v$. Hence
\[
 \frac{\|r\|^2}{n}
 =\frac{\sum_{v\in V} w_v(T)(r\cdot v)^2}{\sum_{v\in V}w_v(T)}\le1.
\]
Let $y=B^{-1}T\widehat x$, let $Y=\sum_jy_j$, and for $1\le i\le d$ let
\[
 R_i=\{x:Y>0,\ |y_j|<\alpha Y/2\text{ for every } j\ne i\}.
\]
These regions use only the forms $Y$ and $y_j\pm\alpha Y/2$. On $R_i$ we have $y_i>(1-(n-1)\alpha/2)Y>Y/2$, which gives~\eqref{eq:narrow} and shows that the regions are pairwise disjoint.

If $T\widehat x/\|T\widehat x\|$ is within $\eta$ of column $i$ of $B$, each coordinate of $y/\|T\widehat x\|$ differs from the corresponding coordinate of $e_i$ by at most $\sqrt n\,\eta<\alpha/4$. Thus $Y/\|T\widehat x\|>1-n\alpha/4>1/2$ and $x\in R_i$. Each column has positive weight, so each $R_i$ contains the required matching.
\end{proof}

\subsection{Completing the proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We prove the bound with $p=m=\nu(\F)$ by induction on $m$. The empty family is immediate. For $1\le m<n^{30n}$, we have $\log_2(m+1)\le30n\log_2 n$. By~\eqref{eq:logmain},
\[
 \hyp(\F)\le \frac md+15n\log_2 n+\ceil{\log_2d}+1
 \le\frac md+16n\log_2 n,
\]
since $\ceil{\log_2d}+1\le d$. Assume that $m\ge n^{30n}$.

In case \textup{(i)} of Lemma~\ref{lem:radial}, apply induction to all the missed members together. Since $dn^{11}\le m/2$, the total number of hyperplanes is at most
\[
 n^{11}+\frac{m}{2d}+16n\log_2 n\le\frac md+16n\log_2 n.
\]
We may therefore work in the coordinates of case \textup{(ii)}.

\smallskip\noindent
\emph{Separating the reserves.}
For $1\le i\le d$, let the reserve $\A_i$ consist of all members of $\F$ contained in $R_i$ and assign it capacity $\nu(\A_i)\ge\rho m$. Cut along the zero sets of the at most $2n+1$ forms defining the regions and of the $n$ coordinates $y_j$, omitting constant forms. Keep the reserves intact, even if some of their members have already been pierced. Every other unpierced member lies in a cell outside all $R_i$, since the signs defining each $R_i$ are constant on a cell. Group these members by cells. These groups and the reserves lie in pairwise disjoint regions, so their matching numbers sum to at most $m$.

We will refine the outside cells so that on each cell some fixed coordinate has absolute value at least $\|y\|_\infty/2$. For each pair of coordinates we compare their sum and their difference with $0$, giving
$J=2\binom n2=n(n-1)$ tests. We perturb each comparison to make a prescribed cut on $d-2$ reserves at the same time. The resulting arrangement uses at most $3n+1+J=(n+1)^2$ hyperplanes, so the number of outside cells is at most
\[
 L=n^{3d},
\]
by the cell bound in the proof of Lemma~\ref{lem:radial} and $1+(n+1)^2\le n^3$.

Let $t=\ceil{\log_2(m+1)}$. Each reserve has enough capacity to participate in all $J$ comparisons, in up to $t$ cuts for each outside cell, and in $t$ final cuts. Indeed,
\begin{equation}\label{eq:room}
 \rho m\ge J+(L+1)t.
\end{equation}
To see this, $\rho\sqrt m\ge n^{3n}=n^3L\ge J+2(L+1)$. Also $t\le2\sqrt m$, since $2^{t-1}\le m$ and $t^2\le 4\cdot 2^{t-1}$ for every positive integer $t$. Thus $\rho m\ge (J+2(L+1))\sqrt m\ge J+(L+1)t$, proving~\eqref{eq:room}.

\smallskip\noindent
\emph{Comparing coordinates.}
For each $j<k$ and each choice of sign, choose a set $I\subseteq[d]\setminus\{j,k\}$ of size $d-2$. We will use a form
\begin{equation}\label{eq:perturb}
 h=y_j\pm y_k+\sum_{i\in I} c_i y_i,\qquad |c_i|\le3\alpha.
\end{equation}
On each selected reserve of current capacity $U_i$, prescribe capacities $0$ and $U_i-1$. No member lies entirely on the positive side, so we keep only the members on the negative side as the new reserve. To apply Lemma~\ref{lem:prescribed} take $h_0=y_j\pm y_k$, $q_i=y_i$ and coefficient bounds $3\alpha$. On $R_i$ the left side of the second inequality in~\eqref{eq:box} is at most
\[
 (2\alpha+3n\alpha^2)y_i<3\alpha y_i.
\]
The forms are independent because the selected indices avoid $j,k$. When $d=2$ we simply use $y_j\pm y_k$. If the form in~\eqref{eq:perturb} is constant, Lemma~\ref{lem:prescribed} implies that all selected families are empty. In this case we reduce their assigned capacities without adding a hyperplane.

At each step refine every outside cell by this cut, discarding the outside members it meets. The sum of the matching numbers of these groups cannot increase by~\eqref{eq:sides}. Leave unselected reserves unchanged. After all $J$ steps the sum of the remaining reserve capacities and the actual matching numbers of the outside groups is at most
\begin{equation}\label{eq:compared}
 m-(d-2)J.
\end{equation}

Fix a remaining outside cell. The signs of the coordinates are fixed there. For each pair choose the comparison in~\eqref{eq:perturb} which, up to sign, compares $|y_j|$ and $|y_k|$. Its perturbation is at most $3n\alpha\|y\|_\infty$ in absolute value. More explicitly, if $\sigma_j,\sigma_k$ are the signs of $y_j,y_k$, use the form with leading terms $y_j-\sigma_j\sigma_k y_k$ and multiply it by $\sigma_j$. If the result is positive declare $j$ larger, and otherwise declare $k$ larger. The selected coordinate has absolute value at least that of the other minus $3n\alpha\|y\|_\infty$. Compare the first 2 coordinates, then the larger one with the third, and continue. The resulting index $k$ is fixed throughout the cell. Once a coordinate of maximum absolute value has been considered, each subsequent comparison can decrease the absolute value of the retained coordinate by at most $3n\alpha\|y\|_\infty$. Including the comparison in which the maximum first occurs, there are at most $n-1$ comparisons. Thus throughout the cell
\begin{equation}\label{eq:winner}
 |y_k|\ge(1-3n^2\alpha)\|y\|_\infty\ge\tfrac12\|y\|_\infty.
\end{equation}

\smallskip\noindent
\emph{Cutting the outside families.}
Assign each outside group its matching number as capacity $M$. For each nonempty group use the binary expansion of $M+1$ to make at most $t$ successive prescribed cuts as described at the start of the section. Each time we split the remainder, we also prescribe capacities $0,U_i-1$ on $d-1$ reserves of current capacities $U_i$. We now check that these $d$ cuts can be made simultaneously.

Choose a set $I\subseteq[d]\setminus\{k\}$ of $d-1$ reserve indices, where $k$ is given by~\eqref{eq:winner}, and let $r$ be the unique index in $[n]\setminus(I\cup\{k\})$. In Lemma~\ref{lem:prescribed} let $h_0=y_r$. For the outside group use $q_k=\pm y_k$, choosing the sign positive on the cell, with coefficient bound $3$. For the reserves use $q_i=y_i$ with bounds $5\alpha$. On a reserve region $R_i$ we have
\[
 |y_r|+3|y_k|+5\alpha\sum_{j\in I\setminus\{i\}}|y_j|
 \le(4+5n\alpha)\alpha y_i<5\alpha y_i.
\]
On the outside cell, by~\eqref{eq:winner},
\[
 |y_r|+5\alpha\sum_{i\in I}|y_i|
 \le 2(1+5n\alpha)|y_k|<3|y_k|.
\]
The $d+1$ forms are independent since, up to sign, they are precisely the coordinates $y_1,\ldots,y_n$. The inequalities hold on all subsequent subfamilies, so Lemma~\ref{lem:prescribed} applies at every step. We leave the other families unchanged even if the hyperplane meets some of their members.

\smallskip\noindent
\emph{Cutting the reserves.}
By~\eqref{eq:room} each reserve now has capacity $U_i\ge t$. Write each $U_i+1$ as a sum of exactly $t+1$ powers of $2$. Its binary expansion uses at most $t+1$ terms since $U_i\le m$. If it uses fewer, split a term greater than $1$ into 2 equal powers, repeating until there are $t+1$ terms. This is possible since $U_i+1\ge t+1$.

Make the corresponding $t$ prescribed cuts simultaneously on all $d$ reserves, separating the next term minus $1$ from each remainder. This time take $h_0=y_n$, $q_i=y_i$ and bounds $5\alpha$. On $R_i$ the left side of the second inequality in~\eqref{eq:box} is at most $(1+5n\alpha)\alpha y_i<5\alpha y_i$. Thus Lemma~\ref{lem:prescribed} applies at every step.

Let $s$ be the number of simultaneous cuts after the comparisons, counting also steps on empty families. Each reduces the sum of the assigned capacities by $d$. By construction, all remaining capacities are of the form $2^h-1$. By~\eqref{eq:compared}, their sum $W$ satisfies $W\le m-(d-2)J-ds$. Lemma~\ref{lem:forestgeometry} now gives
\begin{align*}
 \hyp(\F)
 &\le 3n+1+J+s+\frac Wd+\ceil{\log_2d}\\
 &\le \frac md+3n+1+\frac{2J}{d}+\ceil{\log_2d}\\
 &\le \frac md+16n\log_2 n,
\end{align*}
since $J=nd$ and $5n+1+\ceil{\log_2d}\le6n\le16n\log_2 n$. Thus the bound holds with $m=\nu(\F)$, and $m\le p$ gives~\eqref{eq:main}.
\end{proof}

\section{Proof of Theorem~\ref{thm:disk-depth}}\label{sec:preliminaries}

Let $\F$ be a family of $n$ pairwise disjoint closed disks with the $T(3)$ property and let $m$ be the maximum number of disks met by a line. For $n\le2$ a line through the centers suffices, so assume that $n\ge3$.

We may assume that all radii are positive and no line is tangent to 3 disks. Indeed, a sufficiently small enlargement of the disks preserves disjointness and does not increase $m$. Otherwise, by finiteness, some fixed $m+1$ disks would admit a transversal after arbitrarily small enlargements. Writing these transversals as $u\cdot x=t$ with $\|u\|=1$, we can pass to a convergent subsequence since $t$ is bounded. The limiting line meets the original $m+1$ disks, a contradiction. Within this range, increase the radii one at a time. At each step avoid the finitely many radii for which the new disk is tangent to a line already tangent to 2 previously enlarged disks. The $T(3)$ property is preserved throughout.

Write $D_1,\ldots,D_n$ for the disks, $c_i$ for the center of $D_i$ and $r_i$ for its radius, where $r_1\ge\cdots\ge r_n$. We identify disks with their indices.

We first show that the $2\binom n2$ internal common tangents determined by pairs of disks meet, on average, at least $(n+4)/3$ disks. If $m$ is close to $n/3$, few of these tangents can meet substantially fewer than $n/3$ disks. We use this observation to show that most pairs involving one of the largest disks are far apart relative to their radii. We then count transversals to subfamilies containing 2 of the smaller disks. This forces many pairs of smaller disks to have nested projections onto a fixed axis. We obtain a contradiction by counting triples of projected intervals in which none properly contains another.

\subsection{Counting common tangents}

A \emph{mark} consists of an unordered pair of disks and one of their 2 internal common tangents, as in Figure~\ref{fig:marks}. The \emph{depth} of a mark is the number of disks met by its line.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85]
\draw[fill=gray!12] (-2,0) circle (0.8);
\draw[fill=gray!12] (2,0) circle (0.8);
\draw[densely dashed] (-2,0)--(2,0);
\draw[thick] (-3,-1.3093)--(3,1.3093);
\draw[thick] (-3,1.3093)--(3,-1.3093);
\fill (-2,0) circle (1.5pt) node[left] {$c_i$};
\fill (2,0) circle (1.5pt) node[right] {$c_j$};
\end{tikzpicture}
\caption{The $2$ marks defined by $D_i$ and $D_j$.}\label{fig:marks}
\end{figure}

We use Helly's theorem~\cite{Helly} for intervals here and for planar convex sets
in the proof of Theorem~\ref{thm:bounded}.

\begin{theorem}[Helly's theorem]\label{thm:helly}
Let $d\in\{1,2\}$ and let $\mathcal K$ be a finite family of convex
sets in $\R^d$. If every subfamily of at most $d+1$ members has a
common point, then all members of $\mathcal K$ have a common point.
\end{theorem}

\begin{lemma}\label{marks}
If a subfamily $\mathcal G$ of at least $2$ disks admits a line
transversal, then at least $2$ marks defined by pairs in $\mathcal G$
have lines meeting every disk in $\mathcal G$.
\end{lemma}

\begin{proof}
The line $u\cdot x=t$, where $\|u\|=1$, meets $D_i$ if and only if
$t\in I_i(u)=[u\cdot c_i-r_i,u\cdot c_i+r_i]$. By
Theorem~\ref{thm:helly}, a transversal to $\mathcal G$ with normal $u$
exists if and only if these intervals intersect pairwise, that is,
\begin{equation}\label{eq:disk-projection}
 |u\cdot(c_i-c_j)|\le r_i+r_j
 \qquad\text{for all distinct }D_i,D_j\in\mathcal G.
\end{equation}
Let
\[
 w_{ij}=\frac{r_i+r_j}{\|c_i-c_j\|}.
\]
Since $0<w_{ij}<1$, the normals satisfying~\eqref{eq:disk-projection}
for a given pair form a proper closed arc of length $2\arcsin w_{ij}$
on the circle of directions modulo $\pi$. At either endpoint the
intervals $I_i(u),I_j(u)$ have exactly $1$ point in common. The
corresponding line is an internal common tangent, and if $u$ is feasible
for $\mathcal G$, this tangent meets all of $\mathcal G$.

At a feasible direction, 2 distinct pairs cannot both give equality in~\eqref{eq:disk-projection}, since the unique transversal with that normal would be tangent to at least 3 disks. A singleton component of the intersection would have to be an endpoint of at least 2 arcs. Thus every component is an interval of positive length, and its 2 endpoints give 2 distinct marks.
\end{proof}

\begin{corollary}\label{cor:mark-depth}
For $n\ge3$, the mean depth of the $2\binom n2$ marks is at least $(n+4)/3$. The bound $m\ge(n+4)/3$ also holds for the original family, even if some radii vanish or a line is tangent to 3 disks.
\end{corollary}

\begin{proof}
Count pairs consisting of a mark and a disk met by its line other than
its $2$ defining disks. By $T(3)$ and Lemma~\ref{marks}, each triple
contributes at least $2$ such pairs. Thus
\[
 \sum_{\ell}\bigl(\operatorname{depth}(\ell)-2\bigr)\ge 2\binom n3.
\]
Dividing by $2\binom n2$ and adding $2$ gives $2+(n-2)/3=(n+4)/3$. The last assertion follows since the enlargement at the beginning of this section preserves $m$.
\end{proof}

Let $\varepsilon=10^{-19}$ and suppose for a contradiction that $m\le(1/3+\varepsilon)n$. By Corollary~\ref{cor:mark-depth},
\begin{equation}\label{eq:shallow}
 n\ge\frac{4}{3\varepsilon}
 \qquad\text{and}\qquad
 \sum_{\ell}\big((1/3+\varepsilon)n-\operatorname{depth}(\ell)\big)
 \le\varepsilon n^3.
\end{equation}
All the summands are nonnegative. Let
\[
 \gamma=0.000075,\qquad \sigma=10^{-8},\qquad
 a_*=\floor{(1/3-\gamma)n},\qquad A_*=[a_*],\qquad B=[n]\setminus A_*.
\]
We call a pair $i,j$ \emph{separated} if $w_{ij}<1/10$. We next bound the number of pairs that fail to be separated after we remove a small number of disks from $A_*$.

\subsection{Pairs involving the largest disks}\label{sec:anchor}

We need a simple observation about the width of a triangle, which we also
use in the proof of Theorem~\ref{thm:bounded}. The width of a compact planar
set is the minimum width of a closed strip containing it.

\begin{lemma}\label{lem:triangle-width}
The width of a triangle equals the altitude to a longest side, with
width $0$ in the collinear case.
\end{lemma}

\begin{proof}
Let $a$ be the length of a longest side and $\Delta$ the area. For a nondegenerate triangle, the strip between the line through a longest side and the parallel line through the opposite vertex has width $2\Delta/a$. Conversely, rotate the triangle and an enclosing strip of width $w$ so that the strip is horizontal. Order the
vertices $P,Q,R$ by increasing height and let $X$ on the segment $PR$ have the same
height as $Q$. The disk of radius $a$ about $Q$ contains $PR$, so
$|QX|\le a$. The triangles $PQX$ and $RQX$ have base $QX$ and their
heights sum to at most $w$. Thus $2\Delta\le aw$. The collinear case
is immediate.
\end{proof}

\begin{lemma}\label{sparse}
There is a set $A\subseteq A_*$ with $|A_*\setminus A|<\gamma n$ such that fewer than $\sigma n^2$ pairs in $A\cup B$ involving a disk of $A$ fail to be separated.
\end{lemma}

\begin{proof}
Let $H=\ceil{2\gamma n}$. For each $i\in A_*$ list all $j>i$ with $w_{ij}\ge1/10$, keeping only the first $H$ if there are more than $H$. Let $L$ be the sum of the lengths of these lists. We will show that $L<\sigma n^2$. This will prove the lemma, since we can remove from $A_*$ the indices with lists of length $H$, of which there are at most $L/H<\sigma n/(2\gamma)<\gamma n$. Every pair in the statement that fails to be separated then appears on the list of its smaller index.

Fix $j\in[n]$ and call an index $i$ \emph{selected} if its list contains $j$. Write $N_j$ for the number of selected indices, so $\sum_j N_j=L$. For the moment write $N=N_j$ and $t=\min\{a_*,j-1\}$. Every selected index is at most $t$. Take $c_j$ as the origin and let $C=20$. For every selected $i$ we have
\[
 r_i<\ell_i:=\|c_i\|\le10(r_i+r_j)\le Cr_i.
\]

We will choose marks defined by pairs of selected disks so that each disk with index greater than $t$ meets few of their lines. The bound $H$ on the lengths of the lists will allow us to sum over $j$ without counting any mark too often.

\medskip\noindent\emph{A packing bound.}
In a subfamily of at least 3 disks with radii at most $R$, take 2 centers $p,q$ at maximum distance from each other. For every other center $w$, a transversal to the 3 disks puts $p,q,w$ in a strip of width $2R$. By Lemma~\ref{lem:triangle-width}, $w$ is at distance at most $2R$ from the line through $p,q$. Thus all the centers lie in a strip of width $4R$. This also holds for collections of at most 2 disks.

In particular, the selected disks of radii in $[z,2z]$ have centers in a strip of width $8z$ and within distance $2Cz$ of the origin. The disks lie in a rectangle of sides $12z$ and $4(C+1)z$. Comparing areas gives at most $48(C+1)/\pi< 17C$ disks. Since $8(C+2)=176<2^8$, we can cover $[z,8(C+2)z]$ by 8 intervals of this form. Thus for every $z>0$ the number of selected disks with radii in $[z,8(C+2)z]$ is at most $8\cdot17C<3000$. We will use the bound $P=3000$.

Call the disks with indices greater than $t$ the \emph{tail disks}. Their radii are at most $R=r_{t+1}$. Since $D_j$ is one of them, the strip bound gives a line through the origin within distance $4R$ of every tail center. Let $\omega$ be a unit vector along this line.

\medskip\noindent\emph{Choosing the pairs.}
Partition the plane about the origin into $M=126$ sectors of equal angle, assigning boundary points to just one sector. Each sector has angle $2\pi/M<1/C$. If sector $p$ contains $m_p$ selected centers, then by Cauchy--Schwarz the number of pairs in a common sector is
\[
 \sum_p\binom{m_p}{2}\ge\frac{N^2}{2M}-\frac N2.
\]
For a selected $i$ let $g_i=\ell_i-r_i$ and $s_i=\min\{g_i,r_i\}$. Of the pairs $i<h$ in a common sector retain those for which
\begin{equation}\label{eq:retain}
 10R\le r_h\le\frac{s_i}{2(C+1)}.
\end{equation}
We claim that for each $i$ we discard at most $3P$ partners. Indeed, the packing bound excludes at most $P$ partners in each of the intervals $[R,10R]$ and $[r_i/(2(C+1)),r_i]$. For the remaining partners we have $\ell_h\le Cr_h<r_i$. Let $Q_{ih}=\ell_h c_i/\ell_i$. Since $c_i$ and $c_h$ are in the same sector, $\|Q_{ih}-c_h\|\le\ell_h/C\le r_h$, so $Q_{ih}\in D_h$. The first point of $D_i$ on the segment from $0$ to $c_i$ is at distance $g_i$ from $0$. As $Q_{ih}$ lies on this segment and $D_i\cap D_h=\varnothing$, we have $g_i>\ell_h>r_h$. Thus $r_h\le s_i$, and every remaining discarded partner has radius in $[s_i/(2(C+1)),s_i]$. This proves the claim. In particular, the number $Q$ of retained pairs satisfies
\begin{equation}\label{eq:retainedcount}
 Q\ge\frac{N^2}{2M}-4NP.
\end{equation}

\medskip\noindent\emph{Choosing the tangents.}
A tangent $u\cdot x=\beta$ meets the line in direction $\omega$ through the origin at signed distance $\beta/(u\cdot\omega)$ when $u\cdot\omega\ne0$. We choose a tangent for which $r_h$ controls the numerator and $i$ controls the denominator.

\begin{anchorclaim}\label{cl:anchor-tangent}
For each selected $i$ there is $\lambda_i>0$ such that for every
retained pair $i<h$ some internal common tangent $u\cdot x=\beta$ of
$D_i,D_h$ has $\|u\|=1$ and
\begin{equation}\label{est}
 \lambda_i/2\le|u\cdot\omega|\le2\lambda_i,
 \qquad r_h\le\beta\le(C+1)r_h.
\end{equation}
\end{anchorclaim}

\begin{proof}[Proof of Claim~\ref{cl:anchor-tangent}]
For either internal common tangent of a retained pair $i<h$, choose the unit normal $u$ pointing toward $c_i$. Then
$u\cdot c_i=\beta+r_i$ and $u\cdot c_h=\beta-r_h$. Since $\|Q_{ih}-c_h\|\le\ell_h/C$ and $Q_{ih}=\ell_h c_i/\ell_i$, we have
\[
 \beta=r_h+u\cdot c_h
 \ge r_h+\ell_h\left(\frac{\beta+r_i}{\ell_i}-\frac1C\right)
 \ge r_h+\frac{\ell_h}{\ell_i}\beta.
\]
As $\ell_h<\ell_i$ by~\eqref{eq:retain}, it follows that $\beta\ge r_h$. Also
$\beta=u\cdot c_h+r_h\le(C+1)r_h\le s_i/2$.

Choose coordinates with $c_i=(\ell_i,0)$. By choosing
the signs of $\omega$ and of the second coordinate we may assume that
$\omega$ has nonnegative coordinates. Let $v=(a_i,q_i)$ be the unit
vector in the first quadrant with $a_i=r_i/\ell_i$ and $q_i>0$. It is
normal to a tangent from $0$ to $D_i$ and depends on $i$ but not on $h$.

Some internal common tangent has normal $u=(a',q')$ in the same
quadrant. Indeed, as $u$ moves along the unit circle from $(1,0)$ to
$(0,1)$, the value of $u\cdot(c_i-c_h)$ crosses $r_i+r_h$, since
\[
 \ell_i-(c_h)_1-r_i-r_h\ge g_i-(C+1)r_h\ge g_i/2>0,
 \qquad -(c_h)_2\le Cr_h<r_i+r_h.
\]
For this normal, $a'=(r_i+\beta)/\ell_i$. Using $\beta\le r_i/2$
and $\beta\le g_i/2$ gives
\[
 a_i\le a'\le2a_i,\qquad a'\le (1+a_i)/2.
\]
The midpoint $((1+a_i)/2,q_i/2)$ of $v$ and $(1,0)$ lies in the
unit disk, so $q_i/2\le q'\le q_i$. Both coordinates of $u$ are
therefore within a factor of $2$ of those of $v$. Taking
$\lambda_i=v\cdot\omega>0$ proves~\eqref{est}.
\end{proof}

For each retained pair choose such a mark. Take the strip axis as the
$x$-axis, with $\omega=(1,0)$.

\begin{anchorclaim}\label{cl:anchor-partners}
For fixed $i$ and a fixed tail disk $T$, at most $P$ partners
$h$ give a chosen mark meeting $T$.
\end{anchorclaim}

\begin{proof}[Proof of Claim~\ref{cl:anchor-partners}]
Let $(x,y)$ be the center of $T$, so $|y|\le4R$. If the chosen tangent
with normal $u=(u_1,u_2)$ meets $T$, then
\[
 |u_1x-\beta|\le |u_1x+u_2y-\beta|+|u_2y|
 \le5R\le r_h/2.
\]
By~\eqref{est} this gives $r_h/2\le u_1x\le(C+2)r_h$. In particular,
$x\ne0$. Using $\lambda_i/2\le |u_1|\le2\lambda_i$ yields
\[
 \frac{|x|\lambda_i}{2(C+2)}\le r_h\le4|x|\lambda_i.
\]
The ratio of the endpoints is $8(C+2)$, so the packing bound applies.
\end{proof}

Let $\mathcal M_j$ be the set of the $Q$ chosen marks. Summing Claim~\ref{cl:anchor-partners} over $i$ and $T$ gives at most $NnP$ incidences of these marks with tail disks. Each chosen mark meets at most $t$ disks outside the tail. Since $t\le(1/3-\gamma)n$ and $1+4\gamma<2$, it follows from~\eqref{eq:retainedcount} that
\[
 \sum_{\ell\in\mathcal M_j}
 \big((1/3+\varepsilon)n-\operatorname{depth}(\ell)\big)
 \ge \gamma nQ-NnP
 \ge \frac{\gamma nN_j^2}{2M}-2N_jnP.
\]

A mark defined by $i<h$ belongs to $\mathcal M_j$ only if $j$ is on the list of $i$. Thus each mark is counted at most $H$ times. Summing over $j$ and using~\eqref{eq:shallow} and Cauchy--Schwarz gives
\[
 H\varepsilon n^3\ge\frac{\gamma n}{2M}\sum_j N_j^2-2nPL
 \ge\frac{\gamma L^2}{2M}-2nPL.
\]
If $L\ge\sigma n^2$, dividing by $Ln^2$ gives
\[
 \frac{\gamma\sigma}{2M}\le\frac{2P}{n}+\frac{H\varepsilon}{\sigma n}
 \le\frac{3P\varepsilon}{2}+\frac{(2\gamma+1/n)\varepsilon}{\sigma}
 <2.1\cdot10^{-15}.
\]
This contradicts $\gamma\sigma/(2M)>2.9\cdot10^{-15}$.
\end{proof}

\subsection{Counting transversals to subfamilies}\label{sec:witnesses}

Let $A$ be as in Lemma~\ref{sparse} and let $a=|A|$ and $b=|B|$. For a mark $\ell$, let $X=X_\ell$ and $Y=Y_\ell$ be the proportions of $A$ and $B$ met by its line, respectively. Since $aX+bY\le m$, $a\ge(1/3-2\gamma)n-1$ and $b\ge2n/3$, we have
\begin{equation}\label{budget}
 X+2Y\le1+3(2\gamma+\varepsilon+1/n)\le 1+\lambda,
 \qquad \lambda=0.00046.
\end{equation}
Call a mark defined by 2 disks of $B$ a $BB$ mark and write $\langle f\rangle$ for the average of $f$ over these marks.

We will use the following theorem of Hadwiger~\cite{Hadwiger}.

\begin{theorem}[Hadwiger's transversal theorem]\label{thm:hadwiger}
Let $K_1,\ldots,K_N$ be pairwise disjoint nonempty compact convex sets in the plane, with $N\ge3$. If for every $i<j<k$ some oriented line meets $K_i,K_j,K_k$ in this order, then the whole family has a line transversal.
\end{theorem}

Call a mark a \emph{witness} for a subfamily if its defining pair belongs to the subfamily and its line meets every member. Suppose the disks of a subfamily of size at least 3 have pairwise disjoint projections onto some axis. The order of their projections determines the order, up to reversal, in which a transversal to a triple meets its members. Thus the subfamily has a transversal by $T(3)$ and Theorem~\ref{thm:hadwiger}. Moreover, it has exactly 2 witnesses. Indeed, all the arcs in the proof of Lemma~\ref{marks} avoid the direction of the axis, so their intersection is a closed interval. As in that proof, the interval has positive length and each endpoint gives exactly one witness. Conversely, the normal of any witness is an endpoint of the arc for its defining pair and hence of the interval.

By Lemma~\ref{sparse} and averaging, some $v\in A$ belongs to at most $2\sigma n^2/a$ pairs in $A$ that fail to be separated. Let $A_0$ consist of $v$ and all indices in $A$ separated from $v$. Since $|A_0|\ge a-2\sigma n^2/a>1$, choose $u\in A_0\setminus\{v\}$. Let $e$ be a unit vector along $c_u-c_v$. Let $\mathcal I$ consist of the axes making an angle at most $\pi/3$ with $e$, with directions taken modulo $\pi$.

Consider a sample of at least 2 disks from $A$ and either 1 or 2 disks from $B$. Call the sample \emph{good} if all its disks from $A$ belong to $A_0$ and every pair in the sample involving a disk from $A$ is separated. We claim that every such pair has disjoint projections onto every axis in $\mathcal I$. Indeed, for a separated pair $i,j$, the arc in~\eqref{eq:disk-projection} is centered at the direction perpendicular to $c_i-c_j$ and has radius less than $\arcsin(1/10)$. The arcs for 2 pairs sharing an index intersect by $T(3)$. Thus the centers of the arcs of 2 separated pairs sharing an index are at angular distance at most $2\arcsin(1/10)$.

Now let $i,j$ be a pair in a good sample with $i\in A_0$. If $\{u,v\}$ and $\{i,j\}$ have no common index, the separated pair $\{v,i\}$ shares an index with each of them. The angle between the directions of $c_i-c_j$ and $e$ is therefore at most $4\arcsin(1/10)$. The arc for $i,j$ lies within $5\arcsin(1/10)<\pi/6$ of the direction perpendicular to $e$, so it misses $\mathcal I$. This proves the claim.

For a pair $i,j\in B$, let $I_{ij}=1$ if $D_i$ and $D_j$ have disjoint projections onto some axis in $\mathcal I$, and let $I_{ij}=0$ otherwise. We write $I=I_{ij}$ for the pair and for either of its marks. A good sample with one disk from $B$ has exactly 2 witnesses. The same holds for a good sample with 2 disks from $B$ if their pair has $I=1$.

The next lemma bounds the contribution of the marks with $I=1$ to $\langle Y\rangle$. We count witnesses in 2 ways, first by adding a disk to a sample and then by deleting a disk.

\begin{lemma}\label{budgetlemma}
We have $\langle IY\rangle<0.0016$.
\end{lemma}

\begin{proof}
We sample uniformly without replacement from each of $A$ and $B$, independently. Let $k=1500$. For $s=k,k+1$, let $p_s$ be the probability that a sample of $s$ disks from $A$ and one from $B$ is good. Let $G$ be the probability that the first $k-1$ disks from $A$ lie in $A_0$ and all their pairs are separated.

A random disk from $A$ lies outside $A_0$ with probability at most $2\sigma n^2/a^2<19\sigma$. Let $q_{AA}$ and $q_{AB}$ denote the probabilities that a pair fails to be separated when we choose both disks from $A$ or one from each of $A$ and $B$, respectively. Lemma~\ref{sparse} gives
\[
 q_{AA}\le\frac{\sigma n^2}{\binom a2}<19\sigma
 \qquad\text{and}\qquad
 q_{AB}\le\frac{\sigma n^2}{ab}<5\sigma.
\]
The union bound gives
\begin{equation}\label{eq:goodprob}
 G\ge 1-19\binom{k+1}2\sigma>0.78,\qquad
 p_k\le G,\qquad p_k-p_{k+1}\le(19k+24)\sigma.
\end{equation}
For the last inequality, adding a disk from $A$ can spoil a good sample only if the new disk lies outside $A_0$ or one of the $k+1$ new pairs fails to be separated.

Now sample $k$ disks from $A$ and 2 from $B$. If the sample is good and the pair in $B$ has $I=1$, count its witnesses whose defining pair meets $A$. Otherwise set the count to zero. Let $R$ be half the expected count. We claim that
\begin{equation}\label{eq:deletion}
 \frac{k-1}{k+1}p_{k+1}+R\le(1+\lambda)p_k.
\end{equation}
Choose $k$ disks from $A$ and one from $B$. Consider 2 extensions of this sample, one by a further disk from $A$ and the other by a further disk from $B$. In each case count the witnesses that survive the extension. Set the count to zero for a bad extension. For the second extension also set it to zero if its pair in $B$ has $I=0$. Give the second count weight 2.

If the original sample is bad, both counts vanish. Otherwise it has exactly 2 witnesses. For each such witness $\ell$, the probabilities that the additional disks from $A$ and $B$ meet its line are
\[
 \frac{aX-k}{a-k}\le X
 \qquad\text{and}\qquad
 \frac{bY-1}{b-1}\le Y,
\]
respectively, since every disk already sampled meets the line. By~\eqref{budget}, each witness contributes at most $X+2Y\le1+\lambda$ in expectation to the weighted sum. Thus half the expected weighted sum is at most $(1+\lambda)p_k$.

Conversely, given either extended sample as an unordered family, the added disk is uniformly distributed among its members from the corresponding family. Deleting this disk from a good extension leaves a good sample. A witness of the extension remains a witness precisely when neither of its defining disks is deleted. In a good extension by a disk from $A$, each of the 2 witnesses thus survives with probability at least $(k-1)/(k+1)$. In a good extension by a disk from $B$ with $I=1$, every witness whose defining pair meets $A$ survives with probability at least $1/2$. This cancels the weight 2, so the second extension contributes at least $R$ to half the expected weighted sum. This proves~\eqref{eq:deletion}, which together with~\eqref{eq:goodprob} gives
\begin{equation}\label{eq:Rupper}
 R\le \left(\frac{2}{k+1}+\lambda\right)G+(19k+24)\sigma.
\end{equation}

To bound $R$ from below, sample $k$ disks from $A$ and 2 from $B$. By independence, with probability $G\langle I\rangle$ the first $k-1$ disks from $A$ satisfy the conditions defining $G$ and the pair from $B$ has $I=1$. To obtain a good sample, we also need the last disk from $A$ to belong to $A_0$, its $k-1$ pairs with earlier disks from $A$ to be separated, and all $2k$ pairs with one disk from each family to be separated. By the union bound, the probability lost is at most
\[
 19\sigma+19(k-1)\sigma+2k\cdot5\sigma=29k\sigma.
\]
Each remaining sample has 2 witnesses. Fix the pair of disks drawn from $B$ and one of its 2 marks. For this mark, the probability that the first $k-1$ disks satisfy the conditions defining $G$ and meet its line is at most $G$. If they all meet it, the last disk from $A$ meets it with probability $(aX-k+1)/(a-k+1)\le X$. Averaging over the 2 marks and the choice of the pair from $B$, the contribution of $BB$ witnesses to half the expected number of witnesses on these samples is at most $G\langle IX\rangle$. It follows that
\[
 R\ge G\langle I(1-X)\rangle-29k\sigma.
\]
Since $2IY\le I(1-X)+\lambda$ by~\eqref{budget}, combining the last inequality with~\eqref{eq:Rupper} gives
\[
 \langle IY\rangle\le \frac{1}{k+1}+\lambda+
 \frac{(48k+24)\sigma}{2G}
 <0.0016.\qedhere
\]
\end{proof}

\subsection{Pairs with overlapping projections}\label{sec:near}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:disk-depth}]
For $i\in B$, let $J_i$ be the projection of $D_i$ onto the axis in direction $e$. Form a graph on $B$ in which $i$ and $j$ with $i<j$ are adjacent if and only if $J_j\subsetneq J_i$. We will show that this graph has too few independent triples for its number of edges and the bound on $m$.

First consider any pair $i,j\in B$ with $I_{ij}=0$. Let $\phi\in[0,\pi/2]$ be the angle between the lines spanned by $c_i-c_j$ and $e$. Since the disks are disjoint, their projections onto the line of centers are disjoint. Thus $\phi>\pi/3$. Projecting onto the nearest axis in $\mathcal I$ gives
\[
 \|c_i-c_j\|\cos(\phi-\pi/3)\le r_i+r_j.
\]
In particular, $\|c_i-c_j\|\le 2(r_i+r_j)/\sqrt{3}$ and
\begin{equation}\label{eq:edgeprojection}
 |e\cdot(c_i-c_j)|\le\frac{r_i+r_j}{\sqrt{3}},
\end{equation}
since $\cos\phi\le1/2$. If $i<j$ and $r_j\le r_i/10$, then $(r_i+r_j)/\sqrt{3}<r_i-r_j$, so~\eqref{eq:edgeprojection} gives $J_j\subsetneq J_i$. For fixed $i$, all disks $D_j$ with $j>i$ and $I_{ij}=0$ are contained in the disk of radius $4r_i$ about $c_i$. By disjointness at most $1600$ of these have radius greater than $r_i/10$. Thus at most $1600b$ pairs with $I=0$ are missing from the graph.

Let $E$ denote the number of edges and $T$ the number of independent triples. Applying Corollary~\ref{cor:mark-depth} to $B$ gives $\langle Y\rangle\ge1/3$. By Lemma~\ref{budgetlemma}, $\langle(1-I)Y\rangle\ge1/3-0.0016$. Each pair defines 2 marks, and $Y\le(1+\lambda)/2$ by~\eqref{budget}. Thus
\[
 E\ge \binom b2\frac{2(1/3-0.0016)}{1+\lambda}-1600b>0.331b^2.
\]
An independent triple either contains a pair with $I=0$ or has $I=1$ for all 3 pairs. Each triple of the latter kind has at least 2 witnesses by Lemma~\ref{marks}. The $BB$ marks with $I=1$ give $2b\binom b2\langle IY\rangle$ incidences with disks in $B$. Each witness together with the third disk determines its triple, so
\begin{equation}\label{eq:fewtriples}
 T\le1600b^2+b\binom b2\langle IY\rangle<0.00081b^3,
\end{equation}
where we used $b\ge2n/3>10^{18}$ in both estimates.

For $j\in B$ let $P_j$ be the set of neighbors of $j$ preceding it in the order of the indices. For each $i\in P_j$ we have $P_i\subseteq P_j$ by transitivity of containment. Moreover, all intervals $J_i$ with $i\in P_j$ contain the projection of $c_j$, so the line through $c_j$ perpendicular to $e$ meets all the corresponding disks. Since $b\ge(2/3+\gamma)n$, it follows that $|P_j|\le m\le b/2$.

We claim that for any $j,k\in B$,
\begin{equation}\label{eq:twoneighbors}
 |P_j\cup P_k|<0.825b.
\end{equation}
Let $p=|P_j|$ and $q=|P_k\setminus P_j|$. Count each edge at its later endpoint. For the $r$th vertex from the end of $P_j$, every earlier neighbor belongs to $P_j$, so there are at most $|P_j|-r\le b/2-r$ such neighbors. Thus the vertices in $P_j$ account for at most $pb/2-p(p+1)/2$ edges. Similarly, the $r$th vertex from the end of $P_k\setminus P_j$ has at most $|P_k|-r\le b/2-r$ earlier neighbors. Using the bound $b/2$ for all other vertices gives
\[
 0.331b^2<E\le \frac{b^2}{2}-\frac{p^2+q^2}{2}
 \le \frac{b^2}{2}-\frac{(p+q)^2}{4}.
\]
This proves~\eqref{eq:twoneighbors}, since $2\sqrt{0.169}<0.825$.

Finally, let $s=\floor{0.175b}$. For positive integers $u,v$ with $u+v<s$, let $j$ be the $u$th vertex from the end and $k$ the $v$th vertex from the end among the earlier nonneighbors of $j$. There are $b-u-|P_j|\ge v$ such nonneighbors. Of these, $b-u-|P_j|-v$ precede $k$, and at most $|P_k\setminus P_j|$ of them are adjacent to $k$. Thus by~\eqref{eq:twoneighbors} at least $s-u-v$ choices of an earlier vertex complete an independent triple. Each triple determines $u,v$ uniquely, so
\[
 T\ge\sum_{\substack{u,v\ge1\\u+v<s}}(s-u-v)
 =\binom s3>0.00089b^3,
\]
contrary to~\eqref{eq:fewtriples}.
\end{proof}

\section{Proof of Proposition~\ref{prop:half-example}}\label{sec:half-example}

We use the explicit form of Holmsen's construction given in~\cite{GLZfirst}. The centers lie at rapidly increasing distances from the origin. As seen from the origin, each disk except the first subtends an angle slightly larger than $\pi/2$. This allows us to meet any 2 of these disks by a line through the center of any earlier disk. Once a line meets a disk, its direction restricts which of the later disks it can meet.

\begin{proof}
Let $N=n-1$. For $L>1$, let $q=1/\sqrt{2}+2/L$. Choose $L$ large enough that
\[
 (1-q)L>1+q,\qquad q+2/L<1,\qquad
 2\arcsin(q+2/L)<\bigl(\lfloor N/2\rfloor+1\bigr)\frac{\pi}{N}.
\]
Such a choice is possible since the left side of the last inequality tends to $\pi/2$ and the right side is strictly larger than $\pi/2$.

Let $D_0$ be the unit disk centered at $c_0=0$. For $1\le i\le N$, let $D_i$ be the disk of radius $qR_i$ centered at $c_i$, where
\[
 R_i=L^i,\qquad \theta_i=\frac{(i-1)\pi}{N},\qquad
 c_i=R_i(\cos\theta_i,\sin\theta_i).
\]
The distances from the origin to points of $D_i$ form the interval $[(1-q)R_i,(1+q)R_i]$. By the choice of $L$, these intervals are pairwise disjoint and all lie to the right of $1$. Thus the disks are pairwise disjoint.

Fix $0\le i<j<k\le N$. Choose a line $\ell_0$ through the origin making an angle of at most $\pi/4$ with each of the lines $0c_j$ and $0c_k$. Let $\ell$ be the line through $c_i$ with the same direction as $\ell_0$. For $h\in\{j,k\}$ we have $\|c_i\|\le R_h/L$, so
\[
 \dist(c_h,\ell)\le \dist(c_h,\ell_0)+\|c_i\|
 \le \frac{R_h}{\sqrt{2}}+\frac{R_h}{L}<qR_h.
\]
It follows that $\ell$ meets all 3 disks.

Now let $\ell$ be any line meeting a disk, let $i$ be the least index of a disk it meets, and let $\delta=\dist(0,\ell)$. For every $h>i$ we have $\delta\le 2R_h/L$. Indeed, if $i=0$, then $\delta\le1\le R_h/L$, and otherwise $\delta\le(1+q)R_i\le 2R_h/L$.
For $h>i$ such that $\ell$ meets $D_h$, let $\alpha_h\in[0,\pi/2]$ be the angle between $\ell$ and $0c_h$. Comparing $\ell$ with the line of the same direction through the origin gives
\[
 R_h\sin\alpha_h\le\dist(c_h,\ell)+\delta\le(q+2/L)R_h.
\]
Thus all the corresponding directions $\theta_h$ lie in the arc of radius $\arcsin(q+2/L)$ about the direction of $\ell$ on $\R/\pi\mathbb Z$. The directions are spaced $\pi/N$ apart. By our choice of $L$, the arc is shorter than $\lfloor N/2\rfloor+1$ such gaps, so it contains at most $\lfloor N/2\rfloor+1$ directions. Counting $D_i$ as well gives the bound $\floor{N/2}+2=\ceil{n/2}+1$.
\end{proof}

In particular, for every $\eta>0$ and all sufficiently large $n$, every line in this example meets fewer than $(1/2+\eta)n$ disks. Moreover, 2 parallel lines give the same arc of directions. Counting also the first disk met by each line, we see that the 2 lines together meet at most $\lfloor(n-1)/2\rfloor+3$ disks. Thus for $n\ge6$ no 2 parallel lines pierce the family.

\section{Proofs of Proposition~\ref{thm:close-radii} and Theorem~\ref{thm:bounded}}\label{sec:bounded}

\begin{proof}[Proof of Proposition~\ref{thm:close-radii}]
Enlarge each disk concentrically to radius $400/329$. The enlarged disks still have the $T(3)$ property. By Magazinov's theorem~\cite{Magazinov} applied at scale $400/329$, some line is at distance at most $(329/200)(400/329)=2$ from every center. The centers thus lie in a strip of width $4$. Bisect it into 2 strips of width $2$. Each center is within distance $1$ of the midline of its strip, so the 2 midlines pierce the original disks.
\end{proof}

To prove Theorem~\ref{thm:bounded}, suppose that the radii lie in $[1,C]$. Extend the vertical diameter of each disk by $1$ at each end. We seek a line meeting all these extended diameters. Translating this line up and down by $1$ then gives the desired pair of lines. The advantage of using vertical diameters is that each imposes a convex constraint on the slope and intercept of the line. To apply Helly's theorem we show that every 3 constraints can be satisfied when the diameter of the set of centers is large. We use disjointness only to guarantee this last condition.

\begin{lemma}\label{lem:long-diameter}
Let $C\ge1$, and let $\mathcal D$ be a finite family of closed disks in the plane with radii in $[1,C]$ satisfying $T(3)$. If the set of centers has diameter at least $1000C^3$, then 2 parallel lines pierce $\mathcal D$.
\end{lemma}

\begin{proof}
If there are only 2 disks, take parallel lines through their centers. Otherwise, choose coordinates so that $p=(0,0)$ and $q=(D,0)$ are centers realizing the diameter $D$. Write $c_i=(x_i,y_i)$ for the center of $D_i$ and $r_i$ for its radius. Then $0\le x_i\le D$ and
\[
 |y_i|\le 2C.
\]
Indeed, if $c_i$ is off the $x$-axis, a transversal to the disks centered at $p,q,c_i$ puts these 3 centers in a strip of width $2C$. Since $pq$ is a longest side of the triangle $pqc_i$, the width of this triangle is $|y_i|$ by Lemma~\ref{lem:triangle-width}.

If $H=|x_i-x_j|>2C$, every line meeting $D_i$ and $D_j$ has finite slope $m$ with
\begin{equation}\label{eq:bounded-slope}
 |m|\le \frac{6C}{H-2C}.
\end{equation}
To see this, choose a point on the line in each disk. Their horizontal separation is at least $H-2C$, and their vertical separation is at most $|y_i-y_j|+2C\le6C$.

The line $y=mx+b$ meets $D_i$ if and only if $|y_i-mx_i-b|\le r_i\sqrt{1+m^2}$. In the $(m,b)$-plane consider the strips
\[
 S_i=\{(m,b): |y_i-mx_i-b|\le r_i+1\}.
\]
We show that every 3 strips have a common point. Fix 3 disks, let $H$ be the difference between the largest and smallest $x$-coordinates of their centers, and let $H_0=2C+20C^2$.

If $H\ge H_0$, take a transversal $y=mx+b$ to the 3 disks. By~\eqref{eq:bounded-slope}, $|m|\le 6C/(H_0-2C)\le1/(2C)$. For each of the 3 disks we have
\[
 |y_i-mx_i-b|
 \le r_i\sqrt{1+m^2}
 \le r_i+\frac{Cm^2}{2}
 \le r_i+\frac{1}{8C}<r_i+1.
\]
Thus $(m,b)$ lies in all 3 strips.

Suppose that $H<H_0$. We show that a horizontal line suffices for the 3 extended diameters. For each pair $D_i,D_j$ of the 3 disks, choose a center in $\{p,q\}$ at horizontal distance at least $D/2$ from $c_i$. Since $D/2>H_0$, the disk at this center is distinct from both $D_i$ and $D_j$. By $T(3)$ and~\eqref{eq:bounded-slope}, these 3 disks have a transversal of slope $m$ satisfying
\[
 |m|\le \frac{6C}{D/2-2C}\le\frac{1}{40C^2}.
\]
Applying the transversal inequality to $D_i$ and $D_j$ gives
\[
\begin{aligned}
 |y_i-y_j|
 &\le |m|H_0+(r_i+r_j)\sqrt{1+m^2}\\
 &\le r_i+r_j+|m|H_0+Cm^2\\
 &\le r_i+r_j+\frac{22}{40}+\frac{1}{1600C^3}<r_i+r_j+1,
\end{aligned}
\]
where $H_0\le22C^2$. Thus the 3 intervals $[y_i-r_i-1,y_i+r_i+1]$ intersect pairwise. They have a common point $b$, so $(0,b)$ lies in the 3 strips.

By Helly's theorem in the plane, there is a point $(m,b)$ common to all the strips. Consider the lines $y=mx+b\pm1$. At $x=x_i$, the intervals of radius $r_i$ about their 2 heights overlap since $r_i\ge1$. Their union is the interval of radius $r_i+1$ about $mx_i+b$, which contains $y_i$. Thus for each $i$, at least one of the 2 lines meets the vertical diameter of $D_i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bounded}]
Let $D$ be the diameter of the set of centers and fix a center $p$. The unit disks about the centers are pairwise disjoint and lie in the disk of radius $D+1$ about $p$. Comparing areas gives $|\F|\le(D+1)^2$. Hence $D\ge\sqrt{|\F|}-1\ge1000C^3$, and Lemma~\ref{lem:long-diameter} applies.
\end{proof}

\section{Proof of Theorem~\ref{thm:parallel-translates}}\label{sec:translates}

We compare the projections of the translation vectors with those of a maximum-volume simplex spanned by $d+1$ of them.

\begin{proof}[Proof of Theorem~\ref{thm:parallel-translates}]
Assume $\F$ is nonempty. Translating $S$ if necessary, write $\F=\{S+p:p\in P\}$ with $0\in S$. If $P$ lies in a hyperplane, this hyperplane alone pierces $\F$. We may therefore assume that $P$ affinely spans $\R^d$.

Choose $p_0,\ldots,p_d\in P$ so that $\Delta=\conv\{p_0,\ldots,p_d\}$ has maximum volume, and let $v=\sum_{i=0}^d p_i$. We claim that
\begin{equation}\label{eq:reflected-simplex-containment}
 P\subseteq v-d\Delta.
\end{equation}
Indeed, write $p\in P$ as $p=\sum_{i=0}^d\lambda_i p_i$ with $\sum_i\lambda_i=1$. Replacing $p_i$ by $p$ multiplies the volume by $|\lambda_i|$, since the base opposite $p_i$ stays fixed and the signed height above it is multiplied by $\lambda_i$. By maximality, $|\lambda_i|\le1$. Thus the numbers $(1-\lambda_i)/d$ are nonnegative and sum to $1$, and
\[
 \frac{v-p}{d}=\sum_{i=0}^d\frac{1-\lambda_i}{d}p_i\in\Delta.
\]

By $T(d+1)$ there is a hyperplane $\{x:\ip{u}{x}=t\}$ meeting $S+p_i$ for every $0\le i\le d$, where $\|u\|=1$. Let $[\alpha,\beta]$ be the projection of $S$ onto $u$ and let $w=\beta-\alpha$. For each $i$ we have
\[
 t-\beta\le\ip{u}{p_i}\le t-\alpha.
\]
Thus the projection of $\Delta$ has length at most $w$, which is positive since $\Delta$ is full-dimensional. By~\eqref{eq:reflected-simplex-containment}, the projection of $P$ lies in $[A,A+dw]$, where $A=\min_{p\in P}\ip{u}{p}$.

For $1\le j\le d$, let
\begin{equation}\label{eq:translate-hyperplanes}
 H_j=\{x:\ip{u}{x}=A+\beta+(j-1)w\}.
\end{equation}
For each $p\in P$ choose $j$ with $\ip{u}{p}\in[A+(j-1)w,A+jw]$. Then
\[
 A+\beta+(j-1)w-\ip{u}{p}\in[\beta-w,\beta]=[\alpha,\beta].
\]
Hence $H_j$ meets $S+p$, so the $d$ parallel hyperplanes pierce $\F$.
\end{proof}

The proof applies to compact connected $S$ as well, since its projections onto lines are intervals.

\section{Further questions}

For $d\ge2$, let $C_d^*=\sup_{p\ge1}(T_d(p)-p/d)$. Theorem~\ref{thm:main} and Proposition~\ref{prop:larged} give
\[
 \floor{\log_2 d}\le C_d^*\le16(d+1)\log_2(d+1).
\]
The lower bound comes from $p=d$. For every $p$ of the form $2^h-1$, Corollary~\ref{cor:power-of-two-minus-one} gives an additive term of at most $\ceil{\log_2 d}$.

\begin{question}
Is $T_d(p)\le p/d+C\log_2 d$ for some absolute constant $C$ and all $d\ge2$ and $p\ge1$?
\end{question}

For disks, the gap between Theorem~\ref{thm:disk-depth} and Proposition~\ref{prop:half-example} leads to the following conjecture.

\begin{conjecture}
Every family $\F$ of pairwise disjoint closed disks in the plane with the $T(3)$ property admits a line meeting at least $\ceil{|\F|/2}$ of its members.
\end{conjecture}

It would suffice to pierce $\F$ by 2 lines. For positive radii this is a special case of Eckhoff's conjecture for homothets~\cite{Eckhoff1993}.

For $|\F|\le6$, partition $\F$ into 2 parts of size at most $3$ and apply $T(3)$ to each. For $|\F|=7$, Corollary~\ref{cor:mark-depth} gives a line meeting at least $\ceil{11/3}=4$ disks, and $T(3)$ gives a line meeting the rest. In the example of Proposition~\ref{prop:half-example} the coordinate axes suffice, since each center $c_i$ with $i\ge1$ is within $R_i/\sqrt{2}$ of at least one axis.

\medskip\noindent
\textbf{Formal verification.}
The Lean~4 formalization accompanying the first version of this paper~\cite{GLZfirst} covers Proposition~\ref{prop:larged}, Theorem~\ref{thm:binary}, the earlier disk bound for sufficiently large families, Proposition~\ref{prop:half-example}, and Theorems~\ref{thm:bounded} and~\ref{thm:parallel-translates}. It proves Proposition~\ref{thm:close-radii} assuming Magazinov's theorem. The proofs of Theorem~\ref{thm:main} and of the stronger disk bound in Theorem~\ref{thm:disk-depth} have not been formalized.

\section*{Acknowledgment}
We used OpenAI's ChatGPT in developing and checking the proofs and in writing the manuscript.

\end{document}